\documentclass[11pt,a4paper,reqno]{amsart}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=232mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{2 January 2027}
\dedicatory{\upshape This is the hundred and second paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\R}{\mathbb R}

\newcommand{\D}{\mathcal D}
\newcommand{\Hh}{\mathcal H}
\newcommand{\Pp}{\mathcal P}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\off}{\operatorname{off}}

\newcommand{\one}{\mathbf{1}}

\newcommand{\scal}[2]{\langle #1,#2\rangle}
\title[CGI 102 --- The scalar optimum in matrix approximation]{CGI 102 --- Why the Scalar Optimum Fails in Size Three for Lipschitz Approximation of Operator Monotone Functions}
\hypersetup{pdftitle={CGI 102 — Why the Scalar Optimum Fails in Size Three for Lipschitz Approximation of Operator Monotone Functions}}
\begin{document}
\begin{abstract}
For a continuous nonlinear operator monotone function \(f\) on
\([0,\infty)\) with \(f(0)=0\), put \(m=f'(s)\) and \(2b=f(s)-ms\)
at \(s>0\). The best uniform error of \(m\)-Lipschitz approximation
of \(f\) on the positive matrix cone in operator norm is \(b\)
in sizes one and two and strictly larger in every higher dimension.
In size two a trace-dependent map attains \(b\), but the infimum
over scalar spectral rules exceeds \(b\). A finite spectral formula
and rational estimates bound the worst optimal error ratio to \(b\)
between \((5\sqrt{105}-33)/18\) and \(8992101841/7546368000\).
For recovery from a self-adjoint reading \(Y\) of \(X\ge0\), one
rule attains the sharp intercept in \(b+m\|Y-X\|\) in every dimension.
For the shifted inverse with unknown noise radius, any failure
of simultaneous bounds has a witness in size at most two using
at most three noise levels and four possible inputs.
\end{abstract}
\maketitle
\section{One observation and two error criteria}\label{intro}

Suppose we want the shifted inverse \((I+X)^{-1}\) of a positive
semidefinite matrix, given a single self-adjoint reading \(Y\).
It suffices to estimate \(f(X)=I-(I+X)^{-1}\) and subtract the
estimate from \(I\). Replace each eigenvalue \(y\) of \(Y\) by
\[
 V_1(y)=
 \begin{cases}
  y/4+1/8,&y\le1,\\
  y/(1+y)-1/8,&y\ge1.
 \end{cases}
\]
The estimate \(V_1(Y)\) differs from \(f(X)\) by at most
\(1/8+\|X-Y\|/4\) in operator norm, in every dimension.
A reading within \(0.02\) thus guarantees error at most \(0.13\).
At slope \(1/4\), the inputs \(0,I\) with common reading zero force
the intercept \(1/8\).

Now require the estimator itself to satisfy
\(\|S(A)-S(B)\|\le\|A-B\|/4\) on the positive cone. How closely
can it approximate \(f\) uniformly? The least error in size two is
\(\mathbf{1/8}\). In size three even an arbitrary nonlinear map has
error at least
\[
 \frac18+\frac{46431}{30348400864}>0.12500152
 \qquad\text{(Proposition~\ref{3gap}).}
\]
The size-two rule uses both eigenvalues to adjust each output.
A pair of Gaussian integer Gram matrices in Section~\ref{sec:trace}
explains why treating eigenvalues separately loses accuracy.

A second distinction appears when the instrument leaves its noise
radius unreported. Suppose the radius is either \(1/4\) or \(1/2\)
and insist on the optimal tolerance \(1/6\) at the smaller radius.
At the larger radius the least possible tolerance rises from
\(11/42\) for scalars to \(0.26790802851\ldots\) in every size at
least two, a relative increase of \textbf{2.29\%}
(Proposition~\ref{twonoise}). The same rule must cover both levels.

\subsection{The two criteria}
Use \(\Hh_n\) for the real vector space of Hermitian \(n\times n\)
matrices, \(\Pp_n\) for its positive semidefinite cone, and
\(\|\cdot\|\) for the operator norm. All finite-dimensional results
also hold for real symmetric matrices. We use the order of
self-adjoint operators. The statements for Hilbert spaces concern
bounded operators. In particular, a reading may be indefinite.

Let \(f:[0,\infty)\to\R\) be continuous and operator monotone with
\(f(0)=0\). Constants may be restored by translation. At a specified
\(s>0\), set
\begin{equation}\label{support}
 m=f'(s),\qquad b=\tfrac12(f(s)-sm),\qquad
 r_s(k)=b+mk,\qquad \ell_s(u)=2b+mu.
\end{equation}
The first criterion asks for a rule \(T\) such that
\begin{equation}\label{recovery}
 \|T(Y)-f(X)\|\le b+m\|Y-X\|\qquad(X\ge0,\ Y=Y^*).
\end{equation}
The second asks for the best uniform approximation subject to a
Lipschitz constraint on the map itself. Define
\begin{equation}\label{En}
 L_n(f,m)=
 \inf_{\substack{S:\Pp_n\to\Hh_n\\\Lip(S)\le m}}\ 
       \sup_{X\in\Pp_n}\|S(X)-f(X)\|,\qquad L_\infty=\sup_n L_n .
\end{equation}
Here \(\Lip(S)\) is computed in operator norm on both sides.
Taking the self-adjoint part of an arbitrary estimate cannot increase
either cost. We impose no condition that the estimate lie in the range
of \(f\).

Set \(K_0=8992101841/7546368000<1.191581\).

\begin{thm}\label{main}
With the parameters in \eqref{support}, the best intercept in
\eqref{recovery} in every size is \(b\). One rule valid on every
Hilbert space is \(T(Y)=V_s(Y)\), where
\begin{equation}\label{Vs}
 V_s(y)=
 \begin{cases}
 my+b,&y\le s,\\
 f(y)-b,&y\ge s .
 \end{cases}
\end{equation}
If \(f\) is nonlinear, then
\begin{equation}\label{comparison}
 L_1(f,m)=L_2(f,m)=b<L_3(f,m)\le L_n(f,m)
       \le L_\infty(f,m)\le K_0 b \qquad(n\ge3).
\end{equation}
A single scalar function acting by spectral calculus attains
\(L_\infty\) simultaneously as an upper bound in every size.
In size two a trace-dependent rule attains \(b\), whereas the
infimum over rules \(X\mapsto g(X)\) given by a single scalar
function is strictly greater than \(b\).
\end{thm}

For \(f(x)=x/(1+x)\), \(m=(1+s)^{-2}\) and \(2b=(1-\sqrt m)^2\).
Thus the introductory example has \(s=1\) and
\(1/8<L_3\le L_\infty\le K_0/8\). Complementing the output gives
the same errors for \((I+X)^{-1}\).
A compression after adjoining zero coordinates proves
\(L_n\le L_{n+1}\). Section~\ref{sec:twothree} proves the exact
transition. Section~\ref{sec:finite} gives the finite optimization
formula. The upper bound in \eqref{comparison} follows from an
explicit rational construction in Section~\ref{sec:six}.

\subsection{Unreported noise levels}
Let \(\D\subset[0,\infty)\) be nonempty. For a finite-valued
\(R:\D\to[0,\infty)\), call the requirements \emph{feasible} if
a single rule satisfies
\begin{equation}\label{profile}
 \|T(Y)-f(X)\|\le R(k)
 \quad\text{whenever}\quad X\ge0,\quad\|Y-X\|\le k,\quad k\in\D .
\end{equation}
The rule receives \(Y\) alone. For a fixed \(Y\), a possible input
is a pair \((X,k)\) in \eqref{profile}. It imposes one closed ball
on the output. Any family of these balls with empty intersection
witnesses failure.

\begin{thm}\label{profiles}
The following statements hold for the problem \eqref{profile}.
\begin{enumerate}
\item On a compact interval of levels with a continuous convex
tolerance, feasibility in every size is equivalent to
\(2R(k)\ge f(2k)\) at every level. One rule works on all Hilbert
spaces.
\item For every nonlinear \(f\) and every open interval in
\((0,\infty)\), there are a compact nondegenerate subinterval and a
strictly increasing, strictly concave polynomial tolerance on it
with the following properties. Every pair of levels is feasible
on all Hilbert spaces. In size two, any three possible inputs at
any one reading admit a common estimate, yet four possible inputs
at one reading do not. Three distinct levels already suffice for
this failure.
\item For \(f(x)=x/(1+x)\), any level set and any tolerance,
failure in any size or on any Hilbert space has a witness in
size at most two using at most three levels and four possible
inputs. We give an exact scalar test in
Theorem~\ref{inverse}.
\end{enumerate}
\end{thm}

Each pair in part~2 can use its own rule. An estimate for a
specified triple of inputs may use that triple. The four-input
lower bound concerns witnesses in size two. Theorem~\ref{contract}
gives a general criterion for arbitrary tolerances. With \(q\)
resolvent kernels, counting a positive linear term as one more
component, failure can always be witnessed in dimension at most
\(1+q(q+1)/2\). In contrast, the
strict gap in \eqref{comparison} concerns a single map on a whole
positive cone.

\subsection{Relation to previous work}
The modulus \(\|f(A)-f(B)\|\le f(\|A-B\|)\) on the positive cone
is classical \cite[Theorem~2.3]{kk}. It gives the two-input comparisons used
below. We use the positive integral representation in
\cite[Corollary~5.1]{hansen}. The pointwise majorant needed for
\eqref{recovery} must work for an entire family of noncommuting
inputs at the same reading. Section~\ref{sec:tangent} constructs it
from order bounds on a resolvent.

Two related questions about matrix functions are the Ky Fan
bounds for commutators of operator monotone functions~\cite{cgi56}
and singular-value counts for resolvent commutators~\cite{cgi62}.
In those problems one controls the effect of a prescribed function.
Here we choose the approximating map subject to a Lipschitz budget.
The observation model also differs from adaptive recovery of vector
sums~\cite{cgi101}, where a limited number of readings may be replaced
and the cost is the number of queries. Here one reading must serve
all noise levels under consideration.

For deterministic observation errors, Ettehad and Foucart
\cite{ef} study optimal recovery of a linear functional on a model
set. El Ghaoui \cite{elg} treats worst-case inversion and approximate
inverses under prescribed structured perturbations. Here the
quantity of interest is a function of a positive operator and the
same estimate must satisfy a family of constraints indexed by the
unknown radius. Our test for the inverse uses domination of all
common positive lower bounds. For the structure of maximal lower
bounds in the L\"owner order see Stott \cite{stott}. More
generally, the resolvent expansion leads to two matrix inequalities
on row vectors. The resulting implication is related to the
matricial domination of linear pencils studied by Helton, Klep
and McCullough \cite[Corollary~3.7]{hkm}. Section~\ref{sec:arbitrary}
gives a direct separation proof which also counts the spectral
coordinates of a witness.

The relation between operator Lipschitz functions, commutators
and Schur multipliers is developed in \cite[Sections 3.1 and 3.3]{ap}. We use the
classical factorization of contractive Schur multipliers, as in
\cite[Theorem~1.1]{dd}, in a real symmetric form with free diagonal.
We include the required finite argument. In our optimization the
values of the approximating function are variables. The reduction
starts with unrelated nonlinear maps on individual matrix cones.
This distinction matters for the trace-dependent optimizer in
size two.

\section{A supporting line and a common estimate}\label{sec:tangent}

We use the representation
\begin{equation}\label{loewner}
 f(x)=\beta x+\int_{(0,\infty)} f_\tau(x)\,d\mu(\tau),
 \qquad f_\tau(x)=\frac{x}{\tau+x},\qquad
 \int\frac{d\mu(\tau)}{1+\tau}<\infty,
\end{equation}
where \(\beta\ge0\) and \(\mu\) is positive. It follows from
\cite[Corollary~5.1]{hansen} by separating the endpoint atoms and
absorbing \(1+\tau\) into the measure. Continuity at zero and
\(f(0)=0\) remove the constant atom. On bounded positive operators
the integral converges in norm. Differentiation at \(s>0\) follows
by domination on compact subintervals of \((0,\infty)\). Thus
nonlinearity implies strict concavity and \(f'(s)>\beta\).
We write \(I\) for the identity and sometimes suppress it in
order inequalities.

\subsection{Scalar conditions and the lower envelope of the balls}
For two levels \(k,j\), the inputs \(0,(k+j)I\) can produce
the reading \(kI\). This gives the necessary conditions
\begin{equation}\label{scalar}
 R(k)+R(j)\ge f(k+j)\qquad(k,j\in\D).
\end{equation}
In dimension one these suffice. Indeed, any two possible inputs
differ by at most \(k+j\), and concavity bounds the difference of
the targets by \(f(k+j)\). Pairwise intersecting closed bounded
intervals have a common point. For a single level \(k\), the
dimension-free optimum is \(f(2k)/2\). The estimate
\(f(Y+kI)-f(2k)I/2\) works by
\(X\le Y+kI\le X+2kI\) and scalar concavity on the spectrum of \(X\).

For a reading \(Y\), let
\begin{equation}\label{envelope}
 \D_Y=\{j\in\D:Y+jI\ge0\},\qquad
 V_R(y)=\sup_{j\in\D_Y}\{f(y+j)-R(j)\}.
\end{equation}
The dependence on \(Y\) in this notation is through \(\D_Y\).
These are precisely the possible levels, since \(X=Y+jI\) realizes
level \(j\). An empty set imposes no constraint. Under
\eqref{scalar}, \(V_R\) is finite on the spectrum. For example,
fix \(j_0\in\D_Y\) and use
\(f(y+j)\le f(j+j_0)+f((y-j_0)_+)\).
The common continuity bound \(f(|y-y'|)\) passes to the supremum.

\begin{lem}\label{ball}
For every possible input one has
\(f(X)-R(k)I\le V_R(Y)\).
In finite dimensions feasibility at \(Y\) is equivalent to
\begin{equation}\label{upperV}
 V_R(Y)\le f(X)+R(k)I
 \qquad\text{for every possible }(X,k).
\end{equation}
This test is sufficient on a Hilbert space.
\end{lem}
\begin{proof}
The first assertion follows from \(X\le Y+kI\). In finite
dimensions diagonalize \(Y\) and average a feasible output over
conjugation by all diagonal sign matrices. The possible inputs
are invariant as a family and each error ball is convex, so the
diagonal average remains feasible. The inputs \(Y+jI\) force each
of its entries to be at least the corresponding value in
\eqref{envelope}. This proves necessity. The two order inequalities
give sufficiency directly.
\end{proof}

\subsection{The resolvent calculation}
For an affine tolerance on all nonnegative levels, the scalar
supremum over \(j\ge\max(0,-y)\) is \(V_s(y)\) in \eqref{Vs}.
Indeed \(f(u)-mu\) takes its maximum at \(s\), and here \(u=y+j\).
Even if some of those levels are impossible for the entire reading,
we will use the same pointwise bound.

\begin{lem}\label{tangcert}
Let \(f(x)=x/(1+x)\), \(k,s>0\) and \(\|Y-X\|\le k\), \(X\ge0\).
There is a continuous scalar function \(W\) on \([-k,\infty)\),
depending only on \(k,s\), such that
\begin{equation}\label{tangslack}
 f(X)\ge W(Y),\qquad
 f(y+j)-W(y)\le \ell_s(k+j)
 \quad(j\ge0,\ y\ge-\min(k,j)).
\end{equation}
The second inequality is strict unless \(y=k,\ k+j=s\).
For the scaled kernels \(f_\tau\) the strict margin is uniform
when \((\tau,k,s,j)\) ranges over a compact set with
\(\tau,k,s>0,\ j\ge0,\ k+j\ne s\).
\end{lem}

\begin{proof}
Use \(D=2k,\ A=1+s,\ M=A^2\). We can suppose \(M\ge1+D\).
Indeed, otherwise replace \(s\) in the proof by
\(\sqrt{1+D}-1\le k\). This larger point of tangency strictly
lowers the tangent value at every \(k+j\). This choice affects
only the proof of the upper estimate.

Write \(B=Y+kI\) and \(Z=B-X\). The restrictions are exactly
\begin{equation}\label{dom}
 0\le Z\le B,\qquad Z\le DI.
\end{equation}
For \(0<\lambda<1\), they imply
\[
 Z\le\left((1-\lambda)B^{-1}+\lambda D^{-1}I\right)^{-1}.
\]
For positive invertible operators this follows by inversion twice.
In general add \(\epsilon I\) to all three operators in
\eqref{dom} and pass to the limit on the right, using
\(Dt/(D+\lambda(t-D))\) at a spectral value \(t\) of \(B\).
Choose \(\lambda=1/M\). With
\[
 t=y+k,\quad v=y-k=t-D,\quad z=1+y+j,\qquad
 x(v)=\frac{(D+v)v}{MD+v}
\]
we get \(X\ge x(Y-kI)\). We verify \(1+x>0\) and
\begin{equation}\label{majorantt}
 H(v)=\frac1{1+x(v)}-\frac1z
 \ \le\ 1-\frac2A+\frac{1+k+j}{M}=\ell_s(k+j).
\end{equation}
Inversion of \(I+X\) then gives the required
\(W(y)=1-1/(1+x(v))\).

For \(t\le M-1\), use the identities
\begin{align*}
 (1-v/M)(1+x)-1
   &=\frac{v^2(M-1-t)}{M(MD+v)},\\
 \ell_s(k+j)+1/z
   &=1-v/M+\frac{(z-A)^2}{Mz}.
\end{align*}
Here \(1-v/M>0\). At \(t=M-1\) one has
\(z\ge M-D/2>A\), so equality requires \(v=0,\ z=A\).

For \(t\ge M-1\) one has \(v\ge0\), \(x\ge0\),
\(0<x'<1\), and \(x''>0\), as follows from
\[
 x'=1-\frac{M(M-1)D^2}{(MD+v)^2}.
\]
At the left endpoint
\[
 1+x=\frac{M}{1+D},\qquad
 x'=\frac{1+2D-D^2/(M-1)}{(1+D)^2}\ge\frac1{1+D},\qquad
 z\ge M-\frac D2>\frac{M}{\sqrt{1+D}} .
\]
Consequently \(H'<0\) there. At any zero of \(H'\),
\[
 H''=\frac{2((x')^2-(x')^{3/2})}{(1+x)^3}
          -\frac{x''}{(1+x)^2}<0 .
\]
Thus \(H'\) stays negative. This proves \eqref{majorantt} on the
whole domain.

For \(f_\tau\), scale \(Y,X,k,s,j\) by \(1/\tau\).
The construction, including the maximum of the two choices of
tangency point, is continuous in the parameters. At infinity the
left side of \eqref{majorantt} tends uniformly to zero on the
specified compact sets. The tangent value is bounded away from zero.
Compactness on the remaining bounded domain proves uniform strictness.
\end{proof}

\subsection{Simultaneous bounds}
For the standard kernel, \eqref{tangslack} gives
\(V_s(Y)-r_s(k)I\le f(X)\) by taking the scalar supremum over \(j\).
In the other direction, \(X\le Y+kI\) gives
\(f(X)-r_s(k)I\le V_s(Y)\). The case \(k=0\) follows by
continuity or by taking \(k\downarrow0\) in the bound.
Scaling gives the assertion for each kernel in \eqref{loewner}.
At fixed \(s\), formula \eqref{Vs} is linear in \(f\), as are
\(m,b\). The linear term uses the observation itself, multiplied
by \(\beta\). Integration proves \eqref{recovery}.
The pair of inputs \(0,sI\) at the common reading \(sI/2\)
proves optimality.

We record the strict version in a form used later. For nonlinear
\(f\), consider finitely many comparison levels \(j\) possible
at the same reading as \(k>0\). Then
\begin{equation}\label{strictmax}
 f(X)\ \ge\
 \left[\max_j\{f(y+j)-\ell_s(k+j)+\eta_j\}\right]_{y=Y}.
\end{equation}
The maximum is taken pointwise before spectral calculus.
One can take \(\eta_j=0\) throughout, and a uniformly positive
\(\eta_j\) for any terms whose \((k,s,j)\) stay in a compact
set separated from \(k+j=s\), with \(k,s>0\).
Indeed, restrict \(\mu\) to a compact interval of positive finite
mass in \((0,\infty)\) and use the strict part of
Lemma~\ref{tangcert} there. On the complement use the weak
inequality. The integral of pointwise maxima dominates each
integrated entry. The entries are integrable by \eqref{loewner},
and the linear part satisfies the same weak inequality by
\(X\ge Y-kI\).

To prove Theorem~\ref{profiles}(1), a singleton follows from the
known-level formula. Otherwise minimize
\(R(k)-f(2k)/2\) on the interval, at \(k_0\) say. The one-sided
slopes of a convex function give
\[
 R(k)\ge R(k_0)+f'(2k_0)(k-k_0)\ge r_{2k_0}(k).
\]
At the left or right endpoint only the slope facing the interval
is needed. If \(k_0=0\), an infinite right derivative of \(f\)
is impossible, since the right slopes of \(R\) at zero are bounded
above by a finite chord. With finite right derivative, pass to the
limit \(s\downarrow0\) in \eqref{Vs} and \eqref{recovery},
uniformly on bounded spectral intervals. This proves the claim.

\section{Why the third eigenvalue matters}\label{sec:twothree}

For any \(m\)-Lipschitz map with uniform error \(E\), comparison
of \(0,sI\) gives \(2E\ge f(s)-ms\). In one dimension the restriction
of \eqref{Vs} to \([0,\infty)\) has slope at most \(m\).
In two dimensions we use the trace to decide how much of the
nonlinear correction to apply.

\subsection{The size-two rule}
First take \(f(x)=x/(1+x)\). Write \(X=tI+Z\), with
\(t=\tr(X)/2,\ \tr Z=0,\ r=\|Z\|\). The traceless space has
Euclidean norm, since
\(\|Z\|^2=\tr(Z^2)/2\). The eigenvalues are \(x=t-r,\ y=t+r\).
In these coordinates
\begin{equation}\label{cone2}
 \|tI+Z\|=|t|+r,\qquad X\ge0\ \Longleftrightarrow\ 0\le r\le t.
\end{equation}
Use the tangent deficit
\[
 D(u)=mu+2b-f(u)=\frac{m(u-s)^2}{1+u},\qquad
 D_+(u)=\begin{cases}0,&u\le s,\\D(u),&u>s.\end{cases}
\]
Define
\begin{equation}\label{2rule}
 w(t)=\begin{cases}
 0,&D_+(2t)\le 2b,\\
 1-2b/D_+(2t),&D_+(2t)>2b ,
 \end{cases}
 \qquad S(X)=mX+bI-w(t)D_+(X).
\end{equation}
For \(u\in[0,s]\), \(D(u)\le2b\). Above \(s\), \(D\) increases,
and \(u\le 2t\) for either eigenvalue. Thus
\(0\le D(u)-w(t)D_+(u)\le2b\), giving uniform error at most \(b\).

We check the Lipschitz bound in the two coordinates of
\eqref{cone2}. First fix \(Z\). On the increasing part of \(w\),
the derivative of either correction \(w(t)D_+(t\pm r)\) lies
between zero and
\[
 w'(t)D_+(2t)+w(t)D'_+(2t)=(2-w(t))D'_+(2t)\le2m .
\]
Here \(D'_+\) is increasing. The estimate is \(m\)-Lipschitz
as \(t\) varies.

Now fix \(t\). If \(w=0\) the assertion is immediate.
Where \(x\ge s\), the rule is a fixed convex combination of
\(mX+bI\) and \(f(X)-bI\). The latter has Lipschitz constant
at most \((1+s)^{-2}\) on \(X\ge sI\), by the resolvent identity.
It remains to treat \(w>0,\ x<s\). In this case
\(2t>2s+s^2\), \(r>0\), and \(y>s\). Set \(h=wD(y)\).
The output has scalar part \(mt+b-h/2\) and traceless part
\((m-h/(2r))Z\). Put \(h_r=\partial h/\partial r\). We claim
\begin{equation}\label{radial}
 0\le h_r\le m,\qquad
 h_r\le 2h/r-h^2/(2mr^2).
\end{equation}
The first bound follows from \(D'\). After division by \(h\)
and multiplication by \(y-s\), the second reduces to
\[
 2(z-1)+\xi(1-wz^2/2)\ge0,\qquad
 z=(y-s)/r\in[1,2],\quad \xi=(y-s)/(1+y)\in[0,1].
\]
It suffices to check \(w=1\) at the two endpoints in \(\xi\).

Let \(u\in[0,1]\) be the absolute radial component of a unit
perturbation of \(Z\). The output derivative has norm
\[
 \frac{h_r}2u+
 \sqrt{(m-h_r/2)^2u^2+(m-h/(2r))^2(1-u^2)} .
\]
By \eqref{radial}, the second squared coefficient is at most
\(m(m-h_r/2)\). Writing \(l=h_r/2\), the difference between
\((m-lu)^2\) and the resulting upper bound for the radicand is
\(ml(1-u)^2\). This proves the derivative bound \(m\). Integration
along line segments and continuity at the interfaces prove the
claim at fixed \(t\). Equivalently, each segment may be split where
the radius crosses \(t-s\) or zero. For two arbitrary points,
increase the smaller trace coordinate to the larger one and then
join the traceless parts. This path stays in the cone and its length
equals the distance in \eqref{cone2}.

For \(f_\tau\), apply \eqref{2rule} to \(X/\tau\) at tangency
point \(s/\tau\). Its Lipschitz constant in \(X\) is
\(f_\tau'(s)\). Its error is bounded by
\((f_\tau(s)-sf_\tau'(s))/2\). Integrating the estimates and
adding \(\beta X\) proves \(L_2=b\). The integrals exist in norm
by the error bounds and \eqref{loewner}.

\subsection{Two test matrices in size three}
We give a strict lower bound valid for every nonlinear \(f\).
Choose a real \(\alpha>1\) and set
\[
 \gamma=\alpha(\alpha+1)-1,\qquad
 T=\frac{s}{4}\left(\alpha+3-\frac{\alpha}{\gamma}\right).
\]
Choose \(\alpha\) large enough that \(T>s\) and \(mT>f(T)\).
Such a choice exists because \(f(T)/T\) decreases to \(\beta<m\).

\begin{prop}\label{3gap}
In size three,
\[
 L_3(f,m)\ \ge\ b+
 \frac{mT-f(T)}{2((\alpha+\gamma)^2+2)} .
\]
\end{prop}
\begin{proof}
Suppose \(S\) has Lipschitz constant at most \(m\) and error
at most \(b+\epsilon\). Averaging \(U^*S(UXU^*)U\) over the
unitary group preserves these bounds and makes \(S\) equivariant.
For real matrices use the orthogonal group. Conjugation by the
stabilizer of \(X\) shows that the output is scalar on each
eigenspace. If an input eigenvalue \(u\) lies in \([0,s]\),
its corresponding output lies in
\begin{equation}\label{forced}
 [mu+b-\epsilon,mu+b+\epsilon].
\end{equation}
Indeed, hold all other coordinates fixed and replace \(u\) first
by zero and then by \(s\). Apply the Lipschitz bound and the two
endpoint error bounds.

Take
\[
 X=\begin{pmatrix}
 s/2&s/4&0\\ s/4&s/2&0\\ 0&0&T
 \end{pmatrix},\quad
 H=\begin{pmatrix}1&0&0\\0&0&1\\0&1&0\end{pmatrix},\qquad
 Y=X+(s/4)H .
\]
The two smaller eigenvalues of \(X\) are \(s/4,3s/4\). Since
\(\|H\|=1\), those of \(Y\) lie in \([0,s]\). Its top eigenvector
\((1,\alpha,\gamma)^T\) has eigenvalue \(s(\alpha+3)/4\).
The vector \(v=(-\alpha-\gamma,1,1)^T\) is perpendicular to it
and satisfies \(Hv=v\). Thus \eqref{forced} gives
\[
 v^* S(Y)v\ge v^*(mY+bI)v-\epsilon\|v\|^2.
\]
For \(S(X)\) use \eqref{forced} on the lower two coordinates
in an eigenbasis and the bound \(f(T)+b+\epsilon\) on the top one.
Since \(v_3=1\), this gives
\[
 v^* S(X)v\le v^*(mX+bI)v+\epsilon\|v\|^2-(mT-f(T)).
\]
The difference is at most \(ms\|v\|^2/4\) by the Lipschitz
constraint. The affine terms already contribute that amount.
This proves the lower bound.
\end{proof}

For the introductory example \(s=1\), one may take
\(\alpha=10,\ \gamma=109,\ T=1407/436>3\).
The direction \(v\) tests two forced output coordinates against
a third coordinate outside the interval of tangency.

\subsection{Why both eigenvalues matter in size two}\label{sec:trace}
The rule in \eqref{2rule} uses the trace. The following test
explains the role of this dependence on the second eigenvalue.

For \(f(x)=x/(1+x)\) and \(s=1\), take
\[
 A=\begin{pmatrix}0&0\\0&6/5\end{pmatrix},\qquad
 B=\frac1{10}\begin{pmatrix}3&4\\4&9\end{pmatrix},\qquad
 v=\frac1{\sqrt5}\binom{2}{1}.
\]
Here \(B-A\) has eigenvalues \(\pm1/2\) and \(v\) is a unit
eigenvector for \(1/2\). The eigenvalues of \(B\) are \(1/10,11/10\),
with \((1,2)^T/\sqrt5\) a unit eigenvector for the larger one.
For the recovery rule \(V_1\) in \eqref{Vs}, the deficit from
the line \(x/4+1/8\) is zero up to \(1\) and
\((x-1)^2/[4(1+x)]\) above \(1\). Thus
\[
 v^T\big(V_1(B)-V_1(A)\big)v
 =\frac18+\frac1{5\cdot220}-\frac{16}{25\cdot840}
 =\frac14\|B-A\|+\frac{17}{115500}.
\]
The recovery guarantee holds, yet the Lipschitz bound fails.

\smallskip\noindent\textit{Gaussian integer coordinates.}
Let \(U=\diag(1,i)\) and \(w=(1+i,2-2i)^T\). Then
\[
 10U^*AU=\diag(0,12),\qquad
 10U^*BU=I+ww^*=\begin{pmatrix}3&4i\\-4i&9\end{pmatrix}.
\]
Both scaled matrices are Gram matrices over the Gaussian integers,
since \(12=|2+2i|^2+|2|^2\). Conjugating the test vector to
\(U^*v\) gives the same excess. Thus this test can be realized
with Gaussian integer data and a common normalization.

\begin{prop}\label{separate}
For nonlinear \(f\) in Theorem~\ref{main}, the infimum in \eqref{En}
for \(n=2\), restricted to maps applying the same real scalar
function to both eigenvalues separately, is strictly greater than \(b\).
\end{prop}
\begin{proof}
Use any nonlinear \(f\) satisfying the assumptions of Theorem~\ref{main}
and fix \(s>0\). Suppose \(X\mapsto g(X)\), for a real scalar
function \(g\), has Lipschitz constant at most \(m=f'(s)\) in
size two and uniform error at most \(b+\epsilon\).
Set \(h(y)=my+g(0)-g(y)\). The scalar slope bound makes \(h\)
nonnegative and nondecreasing. The endpoint bounds and
\(f(s)=ms+2b\) give
\[
 b-\epsilon\le g(0)\le b+\epsilon,\qquad h(s)\le 2\epsilon .
\]
For \(y>0\) scale both matrices in the preceding example by
\(5y/6\), writing the results as \(A_y,B_y\). The vector \(v\)
still realizes the positive norm of \(B_y-A_y\). Therefore
\[
 \frac{h(y)}5=v^T h(A_y)v\le v^T h(B_y)v\le h(11y/12).
\]
Indeed, insert \(g(X)=mX+g(0)I-h(X)\) into the Lipschitz
inequality tested on \(v\). The last step uses the two
eigenvalues of \(B_y\) and scalar monotonicity of \(h\).
Choose \(y>s\) with \(my>f(y)\), possible by \eqref{loewner},
and choose a positive integer \(N\) with \((11/12)^Ny\le s\).
Iteration and the uniform error bound give
\[
 my-f(y)-2\epsilon\le h(y)\le 5^N h(s)\le 2\cdot5^N\epsilon.
\]
Hence \(\epsilon\ge (my-f(y))/(2(5^N+1))>0\), independently of
the scalar rule. The construction in Section~\ref{sec:twothree}
attains \(b\) by letting each output eigenvalue depend on both
input eigenvalues.
\end{proof}

\section{An exact finite spectral formula}\label{sec:finite}

This section applies to any continuous real \(f\) on
\([0,\infty)\) and any \(m\ge0\).
For distinct \(t_1,\ldots,t_N\ge0\), let \(e(t_1,\ldots,t_N)\)
be the minimum of \(e\) over \(z_i\in\R\) and real symmetric
matrices \(P,Q\) satisfying
\begin{equation}\label{sdp}
 \begin{gathered}
 |z_i-f(t_i)|\le e,\qquad P,Q\ge0,\qquad P_{ii}+Q_{ii}\le m,\\
 (t_i-t_j)(P_{ij}-Q_{ij})=z_i-z_j\qquad (i\ne j).
 \end{gathered}
\end{equation}
The minimum exists since a constant vector is admissible and
the bounded diagonal controls every entry.

\begin{thm}\label{finite}
The value \(L_\infty(f,m)\) equals the supremum of the minima in
\eqref{sdp}. It suffices to use any nested sequence of finite sets
whose union is dense in \([0,\infty)\). If this supremum is finite,
there exists a continuous function \(g\) with
\(\|f-g\|_\infty\le L_\infty\) such that \(X\mapsto g(X)\) has
Lipschitz constant at most \(m\) on bounded positive operators.
\end{thm}

\begin{proof}
Take a map in size \(N\) and average it as in
Proposition~\ref{3gap}. At the diagonal input
\(T=\diag(t_i)\), write its output as \(\diag(z_i)\). Let \(D\)
have off-diagonal entries \((z_i-z_j)/(t_i-t_j)\) and diagonal zero.
Differentiating the conjugations by \(\exp(uK)\) for real
skew-symmetric \(K\) gives
\begin{equation}\label{schur}
 \|D\circ W\|\le m\|W\|
 \qquad(W=W^T\text{ real},\ \diag W=0),
\end{equation}
where \(\circ\) denotes entrywise product. Indeed \([K,T]\)
ranges over all such \(W\), and equivariance gives the derivative
of the output on the same orbit.

We give the completion argument since the diagonal plays no role
in \eqref{schur}. The cone of pairs
\[
 \big(\off(P-Q),\diag(P+Q)+r\big),\qquad P,Q\ge0,\quad r_i\ge0,
\]
is closed, as its second component bounds both traces.
Here \(\off\) sets the diagonal to zero and \(\diag\) on a matrix
returns its diagonal vector. If \((D,m\one)\) were outside the
cone, separation would give a real symmetric zero-diagonal \(H\)
and a nonnegative diagonal matrix \(A\) with
\[
 -A\le H\le A,\qquad \tr(HD)>m\tr(A).
\]
The two order bounds are obtained by testing the two positive
matrix variables separately. Delete rows with \(A_{ii}=0\),
where \(H\) vanishes as well. Use \(W=A^{-1/2}HA^{-1/2}\),
extended by zeros, in \eqref{schur}. It is a contraction. The
quadratic form at \(A^{1/2}\one\) is \(\tr(HD)\), a contradiction.
This proves \(e(t_1,\ldots,t_N)\le L_N\).

Conversely, choose Gram vectors \(p_i\) of squared norm at most
\(m\) and a signature matrix \(J\) such that
\(P_{ij}-Q_{ij}=\scal{p_i}{Jp_j}\). For any two operators \(X,Y\)
with spectra in the finite set, let \(E_i,F_i\) be their spectral
projections. Define \(U_Xh=\sum_i E_i h\otimes p_i\), and define
\(U_Y\) similarly. Both maps have norm at most \(\sqrt m\).
Since \(E_i(X-Y)F_j=(t_i-t_j)E_iF_j\),
\[
 \sum_i z_i E_i-\sum_i z_i F_i=U_X^*((X-Y)\otimes J)U_Y .
\]
This proves the Lipschitz bound with arbitrary multiplicities.

Suppose the minima on a nested sequence are bounded by \(L\).
A diagonal subsequence of minimizers gives a limiting value at
each point of the countable union. On each finite subset, boundedness
of the Gram matrices gives a feasible completion for these limiting
values. The values are \(m\)-Lipschitz, hence extend continuously
to \(g\) with \(|g-f|\le L\). Uniform spectral approximation of
each bounded positive operator by finite-spectrum operators proves
the asserted operator bound. If the minima are unbounded the
necessary inequality already gives \(L_\infty=\infty\).
\end{proof}

\subsection{A four-point lower bound}
Define \(C_*\) as the supremum of \(L_\infty(f,f'(s))/b\)
over the nonlinear functions in \eqref{loewner} and \(s>0\).
We obtain
\begin{equation}\label{Cstar}
 \frac{5\sqrt{105}-33}{18}\le C_*\le K_0=\frac{8992101841}{7546368000}.
\end{equation}
The upper bound is proved in Section~\ref{sec:six}. The lower
bound already follows from the standard kernel and size four.

\begin{prop}\label{cycle}
For \(S>0,\ t>1\), with \(m\) fixed as in \eqref{support}, one has
\[
 2 L_4(f,m)\ge f(S)-mS-\frac{f(St)-mSt}{t(4t-3)^2}.
\]
\end{prop}
\begin{proof}
Fix \(S>0\) and \(t>1\). Take the four spectral points
\(0,S/2,S,St\) in \eqref{sdp}, retaining the prescribed slope \(m\).
Write \(e\) for the minimum and \(z_0,z_1,z_2,z_3,P,Q\) for a
minimizer. The necessity argument in Theorem~\ref{finite} gives
\(e\le L_4(f,m)\).

Let \(W\) be the symmetric adjacency
matrix with weights \(1/2,1/2,h,-j\) on \(01,12,03,23\), where
\(h=(8t-6)^{-1}\) and \(j=(8t-2)^{-1}\). Let \(A\) be the
diagonal matrix of row sums. Cauchy--Schwarz on the path
\(2,1,0,3\) with reciprocal weights summing to
\(2+2+1/h=1/j\) gives \(A-W\ge0\). Conjugation by the signs
\((1,-1,1,-1)\) gives \(A+W\ge0\). Thus
\(\tr(W(P-Q))\le\tr(A(P+Q))\le m\tr A\).
Substituting the divided differences and multiplying by \(S/2\)
gives
\[
 z_2-z_0+\frac h t(z_3-z_0)-\frac j{t-1}(z_3-z_2)
 \le mS(1+h-j).
\]
Divide by \(1+j/(t-1)\) and put
\[
 \theta=\frac{j/(t-1)-h/t}{1+j/(t-1)}
       =\frac{1}{t(4t-3)^2}\in(0,1).
\]
We get \(z_2-(1-\theta)z_0-\theta z_3\le mS(1-t\theta)\).
Replacing the \(z_i\) by the target values changes the left side
by at most \(2e\). Since \(f(0)=0\), it follows that
\[
 2L_4(f,m)\ge f(S)-mS-\theta\big(f(St)-mSt\big).
\]
\end{proof}

At \(S=s\) this gives \(L_4\ge b+(mst-f(st))/(2t(4t-3)^2)\).
To improve the lower bound we separate the scale of the four
points from the point of tangency.
Take \(f(x)=x/(1+x)\), so \(m=(1+s)^{-2}\) and
\(2b=s^2/(1+s)^2\). For every \(u>0\) one has
\[
 \frac{f(su)-msu}{2b}=\frac{u(2+s-u)}{1+su}.
\]
Set \(S=\lambda s\) with fixed \(\lambda>0\). For every \(s>0\),
\[
 C_*\ge \frac{L_4(f,m)}b
 \ge \frac{\lambda(2+s-\lambda)}{1+s\lambda}
 -\frac{\lambda(2+s-\lambda t)}{(4t-3)^2(1+s\lambda t)} .
\]
Only the explicit lower bound needs to converge as \(s\downarrow0\).
Writing \(x=4t-3>1\), we obtain
\[
 C_*\ge 2(1-x^{-2})\lambda
         -\big(1-(x+3)/(4x^2)\big)\lambda^2.
\]
The coefficient \(1-(x+3)/(4x^2)=(x-1)(4x+3)/(4x^2)\)
is positive. The maximizing scale and the resulting bound are
\[
 \lambda=\frac{4(x+1)}{4x+3},\qquad
 C_*\ge F(x)=\frac{4(x-1)(x+1)^2}{x^2(4x+3)}.
\]
For example \(x=10\) gives \(t=13/4\) and improves the value
\(81/80\) at \(\lambda=1\) to \(1089/1075\) at \(\lambda=44/43\).
Since
\[
 F'(x)=-\frac{4(x+1)(x^2-9x-6)}{x^3(4x+3)^2},
\]
the maximum on \(x>1\) occurs at \(x_*=(9+\sqrt{105})/2\).
Using \(x_*^2=9x_*+6\) gives
\(F(x_*)=(5\sqrt{105}-33)/18\). This proves the lower bound
for the supremum.

\section{A dimension-independent upper bound}\label{sec:six}

For the standard kernel \(f(x)=x/(1+x)\) and \(0\le m<1\),
we construct \(g\) such that \(X\mapsto g(X)\) has Lipschitz
constant at most \(m\) and
\begin{equation}\label{sizegoal}
 \operatorname{osc}_{x\ge0}(f(x)-g(x))
       \le K_0(1-\sqrt m)^2,\qquad
 \operatorname{osc} h=\sup h-\inf h .
\end{equation}
A constant translation halves this bound for the uniform error.
We will use the following consequence of \eqref{sdp}. If a divided
difference kernel, with freely chosen diagonal, is the difference
of two positive kernels whose diagonal sum is at most \(m\),
the function is operator Lipschitz with constant at most \(m\).
This follows from the Gram construction in
Theorem~\ref{finite}.

\subsection{A rational correction}
For \(4/27\le m<1\), write
\[
 m=\frac{1-r}{(1+r)^3},\quad 0<r\le\tfrac12,\qquad
 d=\frac{2r}{1+r},\quad a=\frac{17}{8},\quad c=\frac{13}{5}-4r .
\]
The parameter \(r\) is unique by strict monotonicity. Set
\[
 A=2-a-c,\qquad B=(a-1)/2+c,\qquad C=-c/3.
\]
For \(t=x/r\) put
\[
 p=\frac{1+r}{1+rt},\qquad q=\frac{a+1}{a+t},\qquad
 q_0=\frac{a+1}{a},\qquad J(q)=(a+1)(Aq+Bq^2+Cq^3).
\]
Our function is
\begin{equation}\label{cubic}
 U(t)=J(q_0)-J(q),\qquad
 g(x)=f(x)-\frac{2r^2}{(1+r)^3}U(x/r).
\end{equation}
Here \(U'=Aq^2+2Bq^3+3Cq^4\). The normalization \(U'(1)=1\),
\(U''(1)=-1\) gives \(g'(r)=m,\ g''(r)=0\).
This choice gives a double zero in the positivity check below.

\begin{lem}\label{osc}
For \(t\ge0\) we have \(0\le U(t)\le12/5+6r/5\).
Consequently \eqref{sizegoal} holds, with oscillation at most
\(4/9\) when \(m=4/27\).
\end{lem}
\begin{proof}
At fixed \(t\), \(U\) is affine in \(r\). At each endpoint
\(r=0,1/2\), consider \(F(q)=J(q_0)-J(q)\) on \([0,q_0]\).
One has \(F(0)>0,\ F(q_0)=0,\ F'(0)>0,\ F'(q_0)<0\).
The quadratic \(F'\) changes sign once on this interval.
For the following pairs \(l,h\), substitution gives
\(F'(l)>0>F'(h)\) and \(F''<0\) on \([l,h]\).
The tangent at \(l\) gives the displayed bounds for the maximum.
\[
\begin{array}{cccc}
 r & l&h&F(l)+(h-l)F'(l)\\ \hline
 0&11/20&57/100&8992101841/3773184000<12/5\\
 1/2&1/3&7/20&49452199/16979328<3
\end{array}
\]
Write \(M_0,M_{1/2}\) for the two rational bounds in the last
column, respectively.
For each fixed \(t\ge0\) the expression \(U(t)\) in \eqref{cubic}
is affine in \(r\), including its extension to \(r=0\).
The endpoint bounds therefore give
\[
 0\le U(t)\le M_0+2r(M_{1/2}-M_0).
\]
Since \(t=x/r\) runs through the whole half-line for each \(r>0\),
\eqref{cubic} gives
\begin{align*}
 \frac{\operatorname{osc}(f-g)}{(1-\sqrt m)^2}
 &\le
 \frac{2r^2\big(M_0+2r(M_{1/2}-M_0)\big)}
      {\big((1+r)^{3/2}-\sqrt{1-r}\big)^2}\\
 &\le \frac{M_0+2r(M_{1/2}-M_0)}{2+r}
 \le \frac{M_0}{2}=K_0 .
\end{align*}
The second inequality uses
\[
 \big((1+r)^{3/2}-\sqrt{1-r}\big)^2
 =2r^2(2+r)+(1+r)(1-\sqrt{1-r^2})^2.
\]
The last follows from \(4M_{1/2}<5M_0\).

At \(r=1/2\) we also have \(U\le M_{1/2}<3\), hence
\(\operatorname{osc}(f-g)\le (4/27)\cdot3=4/9\).
\end{proof}

\subsection{A rank-one bound for the negative part}
Use the column \(h=(q,q^2,q^3)^T\), the column \(\one=(1,1,1)^T\)
and the symmetric matrices
\[
 H=\begin{pmatrix}A&B&C\\ B&C&0\\ C&0&0\end{pmatrix},
 \qquad G=H+\frac d{1-d}H\one\one^TH .
\]
For each argument put \(u=h-p\one\) and \(w=p-d\one^THh\).
Multiplying the divided differences of \(g\) by \((1+r)^2\)
gives the kernel
\begin{equation}\label{splitK}
 K_{ij}=p_i p_j-d h_i^THh_j
       =\frac{w_iw_j}{1-d}-d u_i^TG u_j .
\end{equation}
Indeed the difference of the two \(q\)'s divided by the
difference of the two \(t\)'s is \(-q_iq_j/(1+a)\), and
\(\one^TH\one=1\). Use the continuous diagonal, so that
\(K_{ii}=p_i^2-d U'(t_i)\).

The determinant of \(H\) is \(-C^3>0\) and \(C<0\), so \(H\)
has one positive and two negative eigenvalues. In the decomposition
into \(\R\one\) and its \(H\)-orthogonal complement, \(G\)
rescales the positive direction by \(1/(1-d)\). Set
\[
 v=(a-1)/2+3c/10,\qquad \ell=(1,v,C)^T,\qquad
 D=\ell^TG^{-1}\ell.
\]
Since \(G^{-1}=H^{-1}-d\one\one^T\) and
\((v-B)/C=21/10\),
\begin{align}
 D&=2-A+(441/100)C-d(1+v+C)^2,\label{lorentz}\\
 720000(1+r)D&=650160-1132681r+786880r^2-25600r^3>0.\notag
\end{align}
Positivity follows already by dropping the positive quadratic
term and bounding \(r\) by \(1/2\) in the two negative terms.
The \(G\)-orthogonal complement of \(G^{-1}\ell\) is negative
definite. Hence \(G\le\ell\ell^T/D\).

In \eqref{splitK} take the negative kernel to be
\(d(\ell^Tu_i)(\ell^Tu_j)/D\). Adding it to \(K\) gives a positive
kernel. The diagonal sum of the two positive kernels is at most
\(1-d=m(1+r)^2\) precisely when
\begin{equation}\label{onepoly}
 D\left[U'(t)-1+
 \frac{(t-1)(1+r)(2+r(1+t))}{2(1+rt)^2}\right]
 \ \ge\ 2(\ell^Tu)^2\quad (t\ge0).
\end{equation}
This uses \((1-p^2)/d\) for the last fraction.

\subsection{A nonnegative coefficient expansion}
The following finite expansion verifies the inequality. We give
the factors, the coefficient rule and integer lower bounds.
Let \(b_0=1+a,\ h_0=a+t,\ V=(1+r)D\), and set
\begin{align*}
 N={}&(1+rt)^2
 \big(A b_0^2 h_0^2+2B b_0^3 h_0+3C b_0^4-h_0^4\big)h_0^2\\
 &+\tfrac12(1+r)(t-1)(2+r(1+t))h_0^6,\\
 M={}&(1+rt)(b_0h_0^2+v b_0^2h_0+C b_0^3)
       -(1+r)(1+v+C)h_0^3,\\
 S={}&V N-2(1+r)M^2 .
\end{align*}
Thus \(S\) is the difference in \eqref{onepoly} multiplied by
\((1+r)(1+rt)^2h_0^6\). Its degrees in \(r,t\) are at most \(6,8\).
Write \(s_{ij}=[r^it^j]S\).
For \(0\le j\le8,\ 0\le k\le6\) form
\[
 a_{jk}=\sum_{l=0}^j(j+1-l)\sum_{i=0}^k
         \binom{6-i}{k-i}2^{-i}s_{il}.
\]
The inner sum substitutes \(r=z/(2+2z)\) and clears
\((1+z)^6\), and the outer sum divides by \((1-t)^2\) in power
series. Direct multiplication gives \(a_{7k}=a_{8k}=0\).
For the remaining rows the integers \(\lfloor1000a_{jk}\rfloor\)
are as follows, with \(j\) increasing downwards and \(k\) to the right.
\begin{center}
\small
\begin{tabular}{rrrrrrr}\toprule
1482&18863&49415&53991&28556&7328&727\\
69050&242969&345918&265602&121950&32108&3761\\
7504&61141&171877&221597&145703&49491&7046\\
14455&92931&206871&234493&149662&51088&7431\\
7157&49597&115491&132057&82844&27850&3992\\
903&7509&20104&25698&17500&6203&902\\
0&225&819&1186&864&320&48\\ \bottomrule
\end{tabular}
\end{center}
In fact \(a_{60}=0\). Thus
\[
 (1+z)^6 S\big(z/(2+2z),t\big)
      =(1-t)^2\sum_{j,k=0}^6 a_{jk}t^j z^k\ge0
 \qquad(z,t\ge0).
\]
The endpoint \(r=1/2\) follows by continuity. This proves
\eqref{onepoly} and completes the Lipschitz estimate for
\eqref{cubic}.

\subsection{Smaller slopes and integration}
At \(m=0\) use a constant. At \(m=1/20\) use
\[
 g_0(x)=\frac23\left(1-\frac1{1+w+w^2/2}\right),\qquad w=3x/40 .
\]
The divided difference in \(w\) of the parenthesized function is
\(P_iP_j-Q_iQ_j\), with \(P=(1+w/2)/(1+w+w^2/2)\) and
\(Q=(w/2)/(1+w+w^2/2)\). Since \(P^2+Q^2\le1\), the slope bound
after scaling is \(1/20\). With \(D_0=(1+x)(9x^2+240x+3200)\),
\[
 D_0(f-g_0)=x(3x^2+74x+3040),\qquad
 3D_0(2/3-f+g_0)=9x^3+276x^2-2240x+6400.
\]
Both are nonnegative, the quadratic in the second expression
having negative discriminant.

For \(0\le m\le4/27\), the preceding constructions give oscillation
bounds \(1,2/3,4/9\) at slopes \(0,1/20,4/27\), respectively.
Convex combinations of the approximants interpolate the slope
bounds and give
\[
 \operatorname{osc}(f-g)\le
 \begin{cases}
  1-20m/3, &0\le m\le1/20,\\
  124/159-120m/53, &1/20\le m\le4/27.
 \end{cases}
\]
For either affine bound \(A-Bm\), we have \(B>A>0\). Put
\(x=\sqrt m\). Then
\[
 \frac{AB}{B-A}-\frac{A-Bx^2}{(1-x)^2}
 =\frac{(A-Bx)^2}{(B-A)(1-x)^2}\ge0 .
\]
The two values of \(AB/(B-A)\) are \(20/17\) and \(3720/3127\).
Both are less than \(K_0\), completing the oscillation estimate.

\subsection*{Uniform error and integration}
For each kernel \(f_\tau(x)=f(x/\tau)\) in \eqref{loewner},
use the preceding construction at slope \(m_\tau=(1+s/\tau)^{-2}\)
in the variable \(x/\tau\). Add to \(g(\,\cdot\,/\tau)\) the
average of the infimum and supremum of the signed error
\(f_\tau-g(\,\cdot\,/\tau)\). The resulting function \(g_\tau\)
has operator Lipschitz constant at most \(m_\tau/\tau=f_\tau'(s)\)
and satisfies
\[
 \|g_\tau-f_\tau\|_\infty\le \frac{K_0}2(1-\sqrt{m_\tau})^2
 =\frac{K_0}2\big(f_\tau(s)-sf_\tau'(s)\big).
\]
The translation is measurable in \(\tau\) since the infimum and
supremum may be taken over nonnegative rationals. For any bounded
positive \(X\), the function \(\tau\mapsto g_\tau(X)\) is norm
measurable by finite spectral approximation, and the bound above
together with \eqref{loewner} gives norm integrability. Hence
\(\beta X+\int g_\tau(X)\,d\mu(\tau)\) has Lipschitz constant
at most \(\beta+\int f_\tau'(s)\,d\mu(\tau)=m\) and uniform error
at most \(K_0 b\) for the general target in \eqref{loewner}.
This proves \(C_*\le K_0\).

\section{Three noise levels and four possible inputs}\label{sec:four}

We now prove Theorem~\ref{profiles}(2).
Assume throughout this section that \(f\) is nonlinear.
The construction begins with a tangent on one interval and follows
the graph of a translate of \(f\) on a short adjoining interval.
A uniform shift and a polynomial approximation then make the
four-input obstruction strict.

\subsection{Every pair is feasible}
Choose \(0<a<c\) inside the prescribed open interval and write
\(s_0=a+c\). For \(d>c\) define
\begin{equation}\label{Rt}
 R(k)=
 \begin{cases}
 r_{s_0}(k),&a\le k\le c,\\
 f(a+k)-r_{s_0}(a),&c\le k\le d .
 \end{cases}
\end{equation}
The two formulas agree to first order at \(c\).
The function is positive, increasing and concave.

\begin{lem}\label{allpairs}
If \(d-c>0\) is sufficiently small, every two levels in
\([a,d]\) are feasible on every Hilbert space.
\end{lem}
\begin{proof}
It suffices to verify \eqref{upperV} for both levels at any reading
where both are possible. With one possible level, the single-level
test follows by taking the self comparison in the same proof.
For clarity, with true level \(k\) and comparison levels \(i\)
we seek
\begin{equation}\label{needW}
 f(X)\ge
 \left[\max_i\{f(y+i)-R(k)-R(i)\}\right]_{y=Y}.
\end{equation}
Only possible comparisons enter the maximum. We use
\eqref{strictmax} separately for each choice of true level.

Write \(k\le j\) for the two levels. If \(j\le c\) the original
tangent works throughout. Suppose \(j\ge c\), and put
\(\delta=(c-a)/3\). First take \(k\in[a,a+\delta]\).
Use \(s=a+j\) for both choices of true level. Since the first
piece in \eqref{Rt} has slope \(f'(s_0)\ge f'(s)\),
\[
 R(k)+R(j)=f(a+j)+(k-a)f'(s_0)\ge\ell_s(k+j).
\]
Also \(R(j)\ge r_s(j)\). Indeed \(r_s(a)\) increases with
\(s\ge s_0\), since its derivative is \((a-s/2)f''(s)>0\).
For the remaining self comparison, \(2k\) stays separated from
\(s\), so \eqref{strictmax} has a fixed positive margin there,
uniformly for \(j\) in a sufficiently short fixed interval
\([c,c+\epsilon_0]\). At \(j=c\) one has \(2R(k)=\ell_s(2k)\).
Uniform continuity now gives \eqref{needW} also for true level
\(k\) as \(j\) ranges just to the right of \(c\).

For \(k\ge a+\delta\), use \(s=s_0\). Whenever a comparison
involves a point in the second piece, the sum of its two levels
is at least \(s_0+\delta\). Thus it has a uniform positive
margin in \eqref{strictmax}. Both deviations of \(R\) from
\(r_{s_0}\) go uniformly to zero as \(d\downarrow c\).
All other comparisons use the first piece exactly. This proves
\eqref{needW} in both directions. The same argument for the
self terms alone requires only their own level to be possible.
\end{proof}

\subsection{An obstruction at the left endpoint}
Choose \(d\) as in Lemma~\ref{allpairs} and still inside the
prescribed interval. Choose
\[
 \frac{f'(a+d)}{f'(a+c)}<q^2<1,\quad q>0,\qquad
 Y=aI+\epsilon\diag(-1,1),\quad
 X_\pm=\frac{\epsilon}{1-q^2}
       \begin{pmatrix}q^2&\pm q\\ \pm q&1\end{pmatrix}.
\]
Both \(X_\pm\) and \(X_\pm-(Y-aI)\) are positive of rank one,
with trace \(\epsilon(1+q^2)/(1-q^2)\).
For sufficiently small \(\epsilon>0\) this is at most \(2a\).
Use \(X_\pm\) at level \(a\) and \(Y+cI,Y+dI\) at their
respective levels.

A common output for these four inputs can be averaged with its
conjugate by \(\diag(1,-1)\). Its first diagonal entry is at
least \(f(a+d-\epsilon)-R(d)\) and its second is at least
\(f(a+c+\epsilon)-R(c)\). Test the upper side for \(X_-\)
on \((1,q)^T\), a null vector of \(X_-\).
By \eqref{Rt} the excess of these lower bounds over that upper
bound in the quadratic form is
\[
 \epsilon\big(q^2 f'(a+c)-f'(a+d)\big)+o(\epsilon)>0 .
\]
Thus these three distinct levels fail in size two.

\subsection{A fourth input can be necessary}
Let \(\rho\) be the least nonnegative constant for which
\(R+\rho\) is feasible in size two on \([a,d]\).
It is finite, for example by the affine rule on this compact range,
and positive by the strict violation just proved.
The minimum exists by Lemma~\ref{ball}, since adding a constant
to \(R\) subtracts that constant from \(V_R\).
Write \(R_*=R+\rho,\ V=V_{R_*}(Y)\) in a diagonal basis for \(Y\).

\begin{lem}\label{triple}
At every fixed reading in size two, every collection of at most
three possible inputs has a common estimate strictly inside its
\(R_*\)-balls.
\end{lem}
\begin{proof}
For any two possible levels \(k,j\), feasibility before the
shift gives, for every possible input \(X\) at level \(k\),
\begin{equation}\label{pairslack}
 f(X)+R_*(k)I\ \ge\
 f(Y+jI)-R_*(j)I+2\rho I .
\end{equation}
All scalar maxima defining \(V\) are attained since the possible
levels form a compact set. If one level attains both coordinates,
\eqref{pairslack} makes every upper inequality strict and we can
increase \(V\) slightly. Otherwise the two maximizing sets are
disjoint. No kernel of an active upper inequality
\(f(X)+R_*(k)I-V\ge0\) can contain a coordinate axis, by applying
\eqref{pairslack} at the maximizing level of that coordinate.
Thus such a kernel is a single noncoordinate line.

A kernel of an active lower inequality \(V-f(X)+R_*(j)I\ge0\)
must be a coordinate axis. Indeed the slack splits into two
positive matrices
\[
 V-f(Y+jI)+R_*(j)I,\qquad f(Y+jI)-f(X).
\]
The first is diagonal with at most one zero. If the second
annihilates that axis, \(X\) is diagonal. To see this, use
\eqref{loewner}. The positive resolvent differences must
annihilate the axis for almost every \(\tau\) in the nonzero
measure. Hence for some \(\tau>0\) the inverses of
\(\tau I+X\) and \(\tau I+Y+jI\) agree on this coordinate
vector. It is an eigenvector of \(X\), which proves the claim
in size two. Such an input has no active upper inequality.

A perturbation of \(V\) that is positive on all active lower
lines and negative on all active upper lines makes the given
finite collection strict after multiplication by a sufficiently
small positive scalar. This follows by a Schur complement on each
kernel and its orthogonal complement. If no such direction exists,
the convex hull of the lower line projections and the negatives
of the upper line projections contains zero, by strict separation.
Consequently nonzero positive combinations of lower and upper
projections are equal. One coordinate axis alone cannot equal
a positive sum of noncoordinate lines. Two distinct lower axes
give rank two, requiring at least two upper lines. Each input
can supply only one of these four lines. This proves the assertion.
\end{proof}

\begin{lem}\label{uniform3}
There is \(\sigma>0\) such that every collection of at most three
possible inputs at any common reading in size two is feasible
with tolerance \(R_*-\sigma\).
\end{lem}
\begin{proof}
On a bounded set of readings the assertion follows by compactness.
Otherwise a sequence of triples with vanishing best slack has a
converging subsequence of readings, levels and inputs. A strict
estimate at the limiting triple remains strict nearby. Shorter
lists can be padded by repetition.

For unbounded readings diagonalize and order the entries of \(Y\)
as \(y_1\le y_2\). We have \(y_1\ge-d\), and may assume
\(y_2\to\infty\). Put \(\psi(x)=f(x)-\beta x\).
Uniformly for possible inputs,
\begin{equation}\label{large}
 \|\psi(X)-\psi(X_{\rm diag})\|\longrightarrow0 ,
\end{equation}
where \(X_{\rm diag}\) keeps the two diagonal entries of \(X\).
Indeed \(X_{22}\ge y_2-d\), \(X_{11}\ge0\), and
\(|X_{12}|\le d\). For each fixed \(\tau>0\), inversion of the
two-by-two matrix \(\tau I+X\) gives the assertion for \(f_\tau\).
The off-diagonal entry of the inverse tends to zero and each
diagonal correction is bounded by
\(d^2/(\tau\det(\tau I+X))\).
The kernel differences are bounded by \(\min(2,d/\tau)\)
using the resolvent identity. This is integrable in
\eqref{loewner}, proving \eqref{large} along every such sequence.

Set \(R_0(k)=R(k)-\beta k\). The scalar conditions
\eqref{scalar} hold for \(\psi,R_0\) by Lemma~\ref{allpairs}.
At each coordinate the actual diagonal entry \(X_{ii}\) is
possible at level \(k\). Hence
\[
 V_R(Y)\le \beta Y+\psi(X_{\rm diag})+R_0(k)I
          \le f(X)+R(k)I+o(1)I .
\]
The first inequality follows by subtracting \(\beta y_i\) in
\eqref{envelope}, and the second uses \(Y-X\le kI\).
The lower side holds exactly for \(V_R\) by Lemma~\ref{ball}.
Thus \(V_R\) itself has slack at least \(\rho/2\) at tolerance
\(R_*\) for all sufficiently large readings. This completes the
compactness argument.
\end{proof}

Choose \(0<\eta<\min(\rho,\sigma)/3\).
The profile \(R_*-\eta\) satisfies all the pair and triple
requirements with positive slack. It still fails in size two.
Approximate it within \(\eta/2\) by a strictly increasing,
strictly concave polynomial. For instance, after an affine
rescaling of the interval, the Bernstein polynomials converge
uniformly and preserve monotonicity and concavity by their first
and second difference formulas. Uniform convergence follows
from uniform continuity and the binomial variance bound
\(1/(4n)\). Add a sufficiently small positive multiple of
\(2x-x^2/2\) on \([0,1]\). The resulting tolerance remains
positive, dominates \(R\), is above \(R_*-\sigma\), and lies
below \(R_*-\eta/2\). The last comparison forces failure.

At a failing reading use one maximizing input \(Y+jI\) for
each coordinate of the spectral lower bound in \eqref{envelope}.
Add an input violating the upper side and its conjugate by
\(\diag(1,-1)\). A common estimate for these four would give
a diagonal one by sign averaging and hence satisfy the failed
inequality. The four inputs therefore witness failure using
at most three levels. Every pair of levels is feasible and
every triple of inputs admits a common estimate. This proves
Theorem~\ref{profiles}(2).

\section{A contraction test for arbitrary tolerances}\label{sec:arbitrary}

In this section \(f\ne0\) has representation \eqref{loewner}.
Introduce the auxiliary real Hilbert space
\[
 \mathcal K=\R\oplus L^2(\mu;\R),\qquad
 A_t=0\oplus M_{1/(\tau+t)},\qquad
 u_t=\sqrt\beta\oplus\frac{\sqrt\tau}{\tau+t}\quad(t>0),
\]
where \(M\) denotes multiplication. Omit the first coordinate
when \(\beta=0\). The integrability in \eqref{loewner} gives
\(u_t\in\mathcal K\). Write \(q=\dim\mathcal K\).
For a finite sum of resolvent kernels, \(q\) counts the distinct
poles with positive mass, plus one if there is a positive linear
term.

Fix a true level \(k\in\D\), \(k>0\), and a nonempty finite set
of comparison levels \(J\subset\D\). Put
\begin{align*}
 D&=2k,\qquad t_0=k-\min(\{k\}\cup J),\\
 g_j(t)&=f(t+j-k)-R(k)-R(j),\\
 K_j(t)&=A_t+\frac{u_tu_t^*}{f(t)-g_j(t)}
         \qquad (j\in J,\ t>0,\ t\ge t_0).
\end{align*}
Here \(u_tu_t^*\) is the rank-one operator associated to \(u_t\).
Under \eqref{scalar}, \(g_j(t)\le f((t-D)_+)< f(t)\), by scalar
concavity and strict increase.

\begin{thm}\label{contract}
Problem \eqref{profile} is feasible on every Hilbert space if and
only if \eqref{scalar} holds and, for each \(k,J\) as above, there
is a self-adjoint contraction \(0\le\Lambda\le I\) on \(\mathcal K\)
such that
\begin{equation}\label{contractL}
 K_j(t)\le\frac{I-\Lambda}{t}+\frac{\Lambda}{D}
 \qquad(j\in J,\ t>0,\ t\ge t_0).
\end{equation}
Every failure has a finite real symmetric witness. If \(q<\infty\),
one may take the matrix size at most
\(N=1+q(q+1)/2\) and at most \(N+1\) levels. In particular it
suffices to test \(|J|\le N\). At most \(N+2^{\lceil\log_2 N\rceil}\)
possible inputs at one reading suffice.
\end{thm}

\subsection{The two order constraints}
First we show that it suffices to check, in finite dimensions,
\begin{equation}\label{compX}
 f(X)\ge\diag\big(g_{j_i}(t_i)\big),\qquad
 B=\diag(t_i)=Y+kI,\qquad 0\le B-X\le B,DI,
\end{equation}
for all \(k,J,\ t_i\ge t_0,\ j_i\in J\).
Necessity follows from Lemma~\ref{ball}. For sufficiency, a
violation of \eqref{upperV} at a positive level on any Hilbert
space persists with the supremum in \eqref{envelope} restricted to
a finite set of possible levels. Indeed the spectrum is compact and
the common continuity bound permits uniform approximation from
below by a finite maximum. Compress \(Y,X\) to finite-dimensional
subspaces tending strongly to the identity, ordered by inclusion.
All chosen levels stay possible and the norm bound on \(Y-X\)
persists. The continuous functions of the compressions, extended
by zero on the complements, converge strongly to the required
functions by polynomial approximation on common compact spectral
intervals. This applies also to the finite maximum. Thus a
strict violation persists in some finite dimension. Diagonalize
the reading and choose a maximizing comparison at each coordinate.
The case \(k=0\) follows immediately from \eqref{scalar}, since
then \(X=Y\).

In \eqref{compX} a zero coordinate of \(B\) decouples, since
\(0\le X\le B\), and \(g_j(0)\le0\) there. Restrict to \(t_i>0\).
Write \(B-X=WW^*\) and \(w_i=W^*e_i\). The number of columns of
\(W\) is arbitrary. The constraints are
\begin{equation}\label{rowcost}
 \sum_i w_iw_i^*/t_i\le I,\qquad
 \sum_i w_iw_i^*/D\le I .
\end{equation}
We claim that \eqref{compX} for all these \(W\) is equivalent to
\begin{equation}\label{tensor}
 \sum_i K_{j_i}(t_i)\otimes w_iw_i^*\le I
 \quad\text{for all families satisfying \eqref{rowcost}.}
\end{equation}
Use the complexification of \(\mathcal K\) for complex data.

It suffices to prove the equivalence when the first sum in
\eqref{rowcost} has norm strictly less than one. Then pass to the
limit after scaling \(W\) by factors increasing to one.
Set \(G=\diag(f(t_i)-g_{j_i}(t_i))\), \(Ce_i=u_{t_i}\otimes w_i\),
and \(E=I-\sum_i A_{t_i}\otimes w_iw_i^*\). Both \(G,E\) are
strictly positive with bounded inverses. The block matrix with
diagonal blocks \(G,E\) and lower left block \(C\) is positive
if and only if \eqref{tensor} holds for this family, by taking
the Schur complement of \(G\). For the other Schur complement,
\[
 C^*E^{-1}C=f(B)-f(X).
\]
Indeed the extra scalar coordinate contributes \(\beta WW^*\).
At \(\tau>0\), put \(L=(\tau I+B)^{-1}\). The contribution is
\[
 \tau LW(I-W^*LW)^{-1}W^*L
   =\tau\big((\tau I+X)^{-1}-L\big).
\]
This identity follows by multiplication. Integration gives the
claim, so the other Schur complement is exactly \eqref{compX}.

\subsection{Separation and a bound on the witness size}
Condition \eqref{contractL} implies \eqref{tensor} on summing
the two bounds in \eqref{rowcost} with tensor factors \(I-\Lambda\)
and \(\Lambda\).

Suppose now that \eqref{contractL} is infeasible. First we may
restrict it to a finite-dimensional real subspace \(\mathcal E\)
of \(\mathcal K\) and a finite list of pairs \((t,j)\) while
retaining infeasibility. In fact the positive contractions form
a compact set in the weak operator topology, as seen by taking
a compact product of intervals for their matrix coefficients.
Each quadratic form condition is closed, so finitely many such
conditions suffice. Take the span of their test vectors. Any
positive contraction there can be extended by zero.

Write the resulting inequalities on \(\mathcal E\) in the form
\(a_i\Lambda\le F_i\), now using compressions of the coefficients.
The list consists of
\[
 (a_i,F_i)=(1/t_i-1/D,\ I/t_i-K_{j_i}(t_i))
 \quad\text{and}\quad (1,I),\ (-1,0).
\]
Put \(l=\dim\mathcal E\), \(d=l(l+1)/2\). There are vectors \(p_i\)
with indices allowed to repeat, at most \(d+1\) in all, satisfying
\begin{equation}\label{farkas}
 \sum_i a_i p_i p_i^*=0,\qquad \sum_i p_i^*F_i p_i<0 .
\end{equation}
To prove this take the compact convex hull of
\((a_i xx^*,x^*F_i x)\) for unit \(x\) and all indices.
Its projection to the symmetric matrices contains zero in its
interior by the two endpoint constraints. If the hull missed the
open negative vertical ray, a separating functional, nonnegative
on the hull and nonpositive on the ray, would have positive last
coefficient. The ray forces a nonnegative coefficient, and the
interior property rules out zero.
Normalizing this coefficient to one would give
\(x^*F_i x-a_i x^*\Lambda x\ge0\) for a symmetric \(\Lambda\),
a contradiction. A point on the ray belongs to the cone on
these generators. Conic Carath\'eodory in dimension \(d+1\)
gives \eqref{farkas} after absorbing the weights into the vectors.
Equivalently, a linear dependence lets us decrease nonnegative
weights until one term drops out.

Group the sums \(p_ip_i^*\) for the last two constraints as
\(P_+,P_-\). In the following sums retain just the genuine pairs.
Then
\[
 H=\sum_i p_ip_i^*/t_i+P_+=\sum_i p_ip_i^*/D+P_-,
 \qquad
 \sum_i p_i^*K_{j_i}(t_i)p_i>\tr H.
\]
On the support of \(H\) choose \(w_i=H^{-1/2}p_i\).
These vectors satisfy \eqref{rowcost}. Test \eqref{tensor} on
\(\sum_a H^{1/2}e_a\otimes e_a\) for a real orthonormal basis
of the support, embedding the first factor into \(\mathcal K\).
The squared norm is \(\tr H\), and the left quadratic form is
the strictly larger sum just displayed. Hence \eqref{compX}
fails for some real \(W\), using a slight contraction if needed.
Its number \(n\) of rows is at most \(d+1\).

At this reading take the \(n\) inputs \(Y+j_i I\) and the
violating input together with its conjugates by the following
group of diagonal signs. Label the coordinates by distinct vectors
in \(\{0,1\}^h\), \(h=\lceil\log_2 n\rceil\), and use the signs
\((-1)^{a\cdot x}\) on coordinate \(x\) for every binary vector
\(a\). Averaging a common output over the group would leave a
diagonal estimate satisfying the violated comparison. There are
at most \(n+2^h\) inputs and \(n+1\) levels, including the true
one. This proves Theorem~\ref{contract}, including the assertion
about the size of \(J\), since unused comparison levels can be
dropped. A scalar failure uses just two inputs.
\qed

\section{An exact test for the shifted inverse}\label{sec:inverse}

Throughout this section let \(f(x)=x/(1+x)\). The error bounds are
unchanged for estimating \((I+X)^{-1}\) by complementing the output.
The criterion uses one real multiplier for each choice of a true
level and two comparison levels.

\begin{thm}\label{inverse}
For arbitrary \(\D,R\) as in \eqref{profile}, feasibility in size
two is equivalent to feasibility on every Hilbert space. It holds
if and only if \eqref{scalar} holds and the following tests pass.
For every \(k,c,d\in\D\) with \(k>0\), set
\[
 D=2k,\qquad t_0=k-\min(k,c,d),\qquad
 z_j=1+t+j-k,\qquad S_j=R(k)+R(j).
\]
There must exist a common \(\lambda\in[0,1]\) such that, for both
\(j=c,d\) and every \(t\ge t_0\),
\begin{equation}\label{cubicP}
 \big[(1+t)(1+S_j z_j)-z_j\big]\big[D+\lambda(t-D)\big]
      -Dt(1+S_j z_j)\ge0 .
\end{equation}
Levels may repeat. The multiplier may depend on the triple.
\end{thm}

\begin{proof}
In Theorem~\ref{contract} we have \(q=1,\ N=2\).
Thus we need only \(J=\{c,d\}\), allowing \(c=d\).
For \(t>0\) the scalar expression in \eqref{contractL} is
\[
 K_j(t)=\frac1{1+t}+\frac1{(1+t)^2(f(t)-g_j(t))}
       =\left(1+t-\frac{z_j}{1+S_jz_j}\right)^{-1}.
\]
The denominator in the last expression is at least \(\min(t,D)\).
Multiplying \(K_j(t)\le(1-\lambda)/t+\lambda/D\) by the
positive denominators gives \eqref{cubicP}. If \(t_0=0\), include
the endpoint by continuity of the polynomial. The witness bound
in Theorem~\ref{contract} proves both necessity of the tests
in size two and Theorem~\ref{profiles}(3).
\end{proof}

\subsection{A rational example}
Choose
\begin{equation}\label{threeex}
 (a,c,d)=(1/4,1/2,11/20),\qquad
 (R(a),R(c),R(d))=(29/168,43/168,137/504).
\end{equation}
Every pair is feasible in all sizes. For the pair \(l,h\) take
\(\lambda=(1+l+h)^{-2}\) for either true level. For
\(k,j\in\{l,h\}\), set \(v=t-D,\ B=1+k+j,\ S=R(k)+R(j)\).
The left side of \eqref{cubicP} is
\[
 A_0+A_1v+A_2v^2+S\lambda t v^2,
\]
where
\[
 A_0=D(1+SB-B),\quad
 A_1=(1+SB)\lambda(1+D)+SD-D-\lambda B,\quad
 A_2=\lambda S(B+1).
\]
Here \(A_0\ge0\) is exactly the scalar condition.
For each pair the signs of \(4A_0A_2-A_1^2\), in the order
\(ll,lh,hl,hh\), are
\[
 (a,c): (+,0,0,+),\qquad (a,d): (+,0,0,+),\qquad
 (c,d): (+,+,+,+).
\]
These signs follow by substitution, with smallest positive value
\(16775/9144576\). This proves all twelve inequalities on the
full half-lines.

Use the four inputs of Section~\ref{sec:four} with
\(\epsilon=1/500,\ q=49/50\). The rank-one trace is \(4901/49500\).
The exact excess in the null direction is
\[
 f(a+d-\epsilon)-R(d)-R(a)
   +q^2\big(f(a+c+\epsilon)-R(c)-R(a)\big)
   =\frac{12571}{1476607500}>0 .
\]
This numerical example establishes the failure of combining three
levels. The separate assertion that every three possible inputs
can pass uses the shift and compactness argument above.

\subsection{The exact cost of keeping the smaller radius optimal}

\begin{prop}\label{twonoise}
Suppose \(0<a<c\) and \(R(a)=a/(1+2a)\). Put
\[
 D=2a,\qquad P=1+2a,\qquad B=1+a+c,\qquad
 H(v)=\frac{P^2D+v}{P^2D+Pv+v^2}-\frac1{B+v}.
\]
In every size at least two the smallest feasible \(R(c)\) is
\begin{equation}\label{radius2}
 H(v_*)-R(a),\qquad v_*=\arg\max_{-D\le v\le0}H(v).
\end{equation}
The maximizer is unique and interior. The answer strictly exceeds
the scalar value \(H(0)-R(a)\).
\end{prop}
\begin{proof}
For true level \(a\) the self comparison is tight at \(t=D\).
The derivative of \eqref{cubicP} in \(t\) must vanish there,
forcing \(\lambda=P^{-2}\). For the comparison with \(c\),
\eqref{cubicP} is then exactly \(H(v)\le R(a)+R(c)\) for
\(v=t-D\ge-D\), using the positive denominators from
Lemma~\ref{tangcert} at \(s=2a\).

Write \(x_\lambda(v)=\lambda(D+v)v/(D+\lambda v)\), so the
first term of \(H\) is \(1/(1+x_\lambda)\). For \(v\ge0\),
\(x_\lambda\) increases with \(\lambda\). Taking
\(\lambda=B^{-2}\) would give the bound \(f(a+c)\) by
Lemma~\ref{tangcert} at \(s=a+c\). Since \(P^{-2}>B^{-2}\),
\(H(v)\le H(0)\) there. On \([-D,0]\), \(x_\lambda''>0\),
\(x_\lambda'(-D)<0\), and \(x_\lambda'(0)=P^{-2}\).
Thus \(H'(-D)>0\), \(H'(0)=B^{-2}-P^{-2}<0\).
At every stationary point \(0<x_\lambda'<1\), and the computation
of \(H''\) in Lemma~\ref{tangcert} gives strict negativity.
This proves uniqueness and the strict increase over the scalar
cost.

For true level \(c\), use the tangent at \(s=a+c\).
The proposed sum of tolerances is at least \(f(a+c)\).
Also \(R(a)=f(2a)/2\le r_s(a)\), whence \(R(c)\ge r_s(c)\).
The cross and self terms of \eqref{needW} now follow together
from \eqref{strictmax}. This also covers readings at which only
level \(c\) is possible. Necessity in every larger size follows by
adjoining zero coordinates to a size-two obstruction.
\end{proof}

For \(a=0,\ R(0)=0\), the answer is \(R(c)=f(c)\). On a positive
reading one must use \(f(Y)\), which has the required error by
the operator modulus. On an indefinite reading use the single-level
rule. For \(a=1/4,\ c=1/2\), \eqref{radius2} gives
\(0.26790802851<R(c)<0.26790802852\), while the scalar answer
is \(11/42\). In fact
\[
 H(v)=\frac{9/8+v}{9/8+3v/2+v^2}-\frac1{7/4+v}.
\]
On \([-1/2,0]\), the sign of \(H'\) is opposite to the sign of
\(704v^3+1792v^2+1404v+117\). This polynomial is strictly increasing
there, since its derivative is increasing and positive at the left
endpoint. Its root lies between \(-0.09425187937\) and
\(-0.09425187935\), by substitution. Bisecting further and evaluating
\(H\) gives \(100(R(c)/(11/42)-1)\approx2.29216\), the relative
percentage increase quoted in the introduction.

\section{Scope and verification}

The bounds in \eqref{Cstar} leave the exact value of \(C_*\) open. The finite spectral formula allows sharper lower bounds
for individual functions and slopes. For unreported noise levels
the dimension bound in Theorem~\ref{contract} is sharp for one
resolvent. Its optimal dependence on the number of poles for
rational functions is undetermined by our argument.

The accompanying programs expand the coefficient certificate of
Section~\ref{sec:six} over the rationals and recover the same
coefficients by interpolation from the divided difference formula.
They also check the scalar range, the four-point bound, the
size-two estimates and the size-three test matrices in exact
examples, the two Schur complements of Section~\ref{sec:arbitrary},
the full half-line
checks in \eqref{threeex}, and a rational enclosure of the maximum
in \eqref{radius2}. The identities and coefficient rule in the text
suffice to verify the general bounds. The fourteen checks include
the Gaussian integer realization, optimization of the four-point
scale, the rational oscillation bounds and an independent check of
the coefficient table and numerical examples. See \texttt{anc/README.txt} for the reproduction instructions and
\texttt{anc/} for the programs and reference logs.

\section*{Contributions and AI assistance}
Rui Hao directed the research on optimal recovery and Lipschitz approximation of operator monotone functions and selected the questions studied here.

ChatGPT and Codex assisted with the proofs, examples, literature review, verification programs, numerical checks and manuscript preparation. AI generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
{\footnotesize\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this manuscript or its ancillary
files for AI training or fine-tuning without the rights holder's
express written consent.\par}
\end{document}